\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs,mathtools}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={How Clark measures concentrate on a fat Cantor set},
 pdfsubject={Local mass and the transition from continuous to atomic measures}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ind}{\mathbf1}

\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}

\newcommand{\T}{\mathbb T}

\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries How Clark measures concentrate on a fat Cantor set\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\newcommand{\B}{\mathcal B}
\newcommand{\gap}{\mathcal G}
\newcommand{\K}{\mathcal K}
\newcommand{\ellg}{\mathcal L}
\newcommand{\impart}{\operatorname{Im}}
\newcommand{\realpart}{\operatorname{Re}}
\begin{abstract}
Draw two points independently on a circle and let \(d\) be the
length of the shorter arc between them. If both draws use the
same probability distribution, the expected value of \(1/d\)
is always infinite. We can make it finite by confining the
points to two arcs a positive distance apart. Can we still
make it finite if exactly the same open arcs have positive
probability for both draws?

We construct a Cantor set \(K\) on the circle that occupies
half the circumference. We give a family of probability
distributions on \(K\), each assigning positive probability
to every open arc that meets \(K\). We prove that the expected
value of \(1/d\) is finite for \emph{any two distinct distributions}
in this family, one for each draw.

These distributions are Clark measures indexed by a real
parameter \(t>0\). For every pair of distinct parameters we
prove that the expected value of \(1/d^a\) is finite for
\(0<a<3/2\) and infinite for \(a>3/2\). As we vary \(K\)
in our construction, finiteness at \(a=3/2\) holds precisely
when almost every measure in the family is concentrated on
countably many points.
\end{abstract}

\section{How close are two independent points?}

Choose two points independently on a circle of circumference
one. Write \(d\) for the length of the shorter arc joining them.
To give extra weight to close encounters, consider the reciprocal
distance \(1/d\), with value \(+\infty\) if the points coincide.
Can we spread the probability around the circle so evenly that
the mean of \(1/d\) is finite?

If we use the same distribution for both draws, the answer is
no. Divide the circle into \(m\) equal half-open arcs and let
\(p_i\) be the probability of landing in the \(i\)-th arc.
Two points in the same arc are less than \(1/m\) apart. Hence
\[
 \Prob(1/d>m)\ \ge\ \sum_{i=1}^m p_i^2
               \ \ge\ \frac1m\left(\sum_{i=1}^m p_i\right)^2
               \ =\ \frac1m .
\]
For any \(M\), a pair at distance \(d\) satisfies \(1/d>m\)
for at most \(1/d\) of the integers \(1\le m\le M\). Thus
\[
          \E[1/d]\ \ge\ \sum_{m=1}^M\Prob(1/d>m)
                    \ \ge\ \sum_{m=1}^M\frac1m .
\]
The right side grows without bound.

With different distributions we could simply confine the
points to two short arcs on opposite sides of the circle. Require instead that
exactly the same open arcs have positive probability under
both distributions. This is what it means for the distributions
to have the \emph{same support}.

Let \(q_i\) be the probability that the second point lands in
arc \(i\). The probability of landing in the same arc is now
\(\sum_i p_iq_i\). Rotate the partition to avoid endpoints
carrying positive mass under either distribution. There are
only countably many such points. The two lists then have
zeros in the same places, but where \(p_i\) is large, \(q_i\)
can be tiny. Can close encounters remain rare enough at all scales
to make \(\E[1/d]\) finite?

Yes. On the circle we construct a Cantor set
\(K\) of length \(1/2\) and probability distributions \(\nu_t\),
\(t>0\), each with support \(K\). Draw one point from \(\nu_t\)
and the other independently from \(\nu_u\). Measuring \(d\)
along the circle as before, we obtain
\[
         \E[1/d]<\infty\quad\Longleftrightarrow\quad t\ne u.
\]
This holds however close the parameters are. Theorem~\ref{energy}
gives the sharp threshold for higher powers of \(1/d\).

\newpage
\subsection{One Cantor set, many distributions}

On our circle of circumference one, start with a closed arc
of length \(3/4\). Remove an open interval
of length \(1/8\) from its middle. From the middle of each
remaining piece remove an interval of length \(1/32\), then
one of length \(1/128\) from each of the four pieces, and so on.
At each step the number of new gaps doubles and their individual
lengths fall by a factor of four. The total length removed is
\(1/8+1/16+1/32+\cdots=1/4\). The remaining set \(K\) has
length \(1/2\) but contains no interval. This is a fat Cantor set.
Only the points are restricted to \(K\). The distance between
them includes the lengths of all gaps along the shorter arc.

How do we get many distributions on this one set? Choose a
point \(X\) uniformly from \(K\), using ordinary length, and
make a single observation at \(X\). We will use the distribution
of \(X\) given the value observed.

The observation compares the amounts of \(K\) on either side
of \(X\), giving greater weight to nearby pieces. We use the
circular Hilbert transform of the indicator of \(K\), given
in coordinates modulo one by
\[
       H_K(x)=\mathrm{p.v.}\int_K\cot\!\big(\pi(x-s)\big)\,ds .
\]
The principal value is the limit obtained by omitting a symmetric
arc about \(x\) and shrinking it to zero. We record the observation
as \(t=\exp(-\pi H_K(X))\), a positive number containing the same
information. This is the parameter indexing the distributions above.
For almost every \(t\), the conditional distribution of \(X\)
given this observation is the Clark measure \(\nu_t\).

How well does this observation locate \(X\)? Fix the original
point and draw a second point from the corresponding \(\nu_t\).
For almost every original point, the probability of landing
within \(2^{-n}\) of it is \(n^{-2+o(1)}\) as \(n\to\infty\).
An independent uniform draw on the circle would give only
\(2^{1-n}\). We will see how changing the gap lengths can
slow the decay to a power of \(\log n\), or even give positive
probability to the original point itself.

\subsection{Varying the gaps}

Let \(g_j\) be the length of each gap removed at step \(j\).
In the example \(g_j=4^{-j}/2\). We now allow a factor \(j^\gamma\)
for any fixed real \(\gamma\). To keep the final length equal
to \(1/2\), we start with an arc whose length \(D\) is \(1/2\)
plus the total length of all the gaps. Thus on \(\T=\R/\Z\)
we take positive lengths satisfying
\begin{equation}\label{lengths}
       g_j\asymp 4^{-j}j^\gamma,\qquad
       D=\tfrac12+\sum_{j\ge1}2^{j-1}g_j<1 .
\end{equation}
Here \(\asymp\) means that the ratio stays between two positive
constants independent of \(j\). Starting with \([0,D]\), remove
a central open gap of length \(g_j\) from each surviving
interval at step \(j\).
All intervals after stage \(j\) have length
\[
      2^{-j}\left(\tfrac12+\sum_{k>j}2^{k-1}g_k\right)\asymp2^{-j}.
\]
This leaves a set \(K\) of length \(1/2\) containing no interval.
Record each left turn by a zero and each right turn by a one.
Each string of \(j\) turns selects a piece of \(K\) of length
\(2^{-j-1}\). Thus the turns describing a uniform point \(X\)
of \(K\) are independent and equally likely to go either way.

The square in \(4^{-j}=(2^{-j})^2\) is deliberate. At distance
\(d\) from a short gap of length \(g\ll d\), the derivative of
the cotangent kernel in the Hilbert transform gives a contribution
of order \(g/d^2\) from that gap. At the scale of a parent
interval, \(d\asymp2^{-j}\), this leaves just \(j^\gamma\).
Unusually close approaches to the gaps will change the answer.

To compare \emph{every} pair of observations, we must still
define \(\nu_t\) at the exceptional parameters where conditioning
alone leaves the choice open. We do this analytically.

Extend the cotangent integral into the upper half-plane and
exponentiate. With the sign and factor below, the resulting
function \(h\) has boundary value \(-t\) at the sampled point,
almost surely. To select this level, use a fractional linear
map with a pole at \(-t\), normalized to fix \(i\) so the
resulting measure has total mass one.

For \(\impart z>0\) put
\begin{equation}\label{functions}
 \ellg(z)=\pi\int_K\cot\!\big(\pi(s-z)\big)\,ds,\quad
 h(z)=\exp\ellg(z),\quad H_t(z)=\frac{t h(z)-1}{h(z)+t},\quad t>0 .
\end{equation}
The Clark measure \(\nu_t\) is the probability determined by
\begin{equation}\label{law}
                 H_t(z)=\int_\T\cot\!\big(\pi(s-z)\big)\,d\nu_t(s).
\end{equation}
Section~\ref{disintegrate} verifies the normalization and proves
that these measures give the conditional distributions above.
Write \(B_n(x)=\{s:\|s-x\|_{\T}\le2^{-n}\}\), using circular distance.

\begin{theorem}\label{typical}
For Lebesgue-almost every \(t>0\) and \(\nu_t\)-almost every \(x\),
\[
 \nu_t(B_n(x))=
 \begin{cases}
 n^{-(2+\gamma)+o(1)},&\gamma>-2,\\
 (\log n)^{-2+o(1)},&\gamma=-2,\\
 \nu_t(\{x\})+o(1),\quad \nu_t(\{x\})>0,&\gamma<-2 .
 \end{cases}
\]
In the first two cases almost every measure is singular continuous
and gives full mass to a set of Hausdorff dimension zero. In the third
case almost every measure is purely atomic.
\end{theorem}

Can a single point still have positive conditional probability
for an exceptional observation when almost every measure is
continuous?

\begin{theorem}\label{all}
Every \(\nu_t\), \(t>0\), is atomless if and only if \(\gamma\ge-1\).
For \(\gamma<-1\) put
\[
        \mathcal E=\{t>0:\nu_t\text{ has at least one atom}\}.
\]
Then \(\mathcal E\) is a countable union of compact nowhere dense
sets, yet \(\dim_H(\mathcal E\cap I)=1\) for every nonempty open
interval \(I\subset(0,\infty)\). More precisely, given also
an open arc \(O\) meeting \(K\), there is a compact subset of
\(I\) of dimension one on which every parameter gives an atom
in \(O\) of mass at least a common constant \(c_{I,O}>0\).
\end{theorem}

For \(-2\le\gamma<-1\) these exceptional parameters have length
zero even though they have full dimension in every interval.
Below \(-2\), almost every parameter gives a purely atomic measure,
yet a dense countable intersection of open sets of parameters gives
measures without a single atom.

\subsection{The threshold for inverse powers of distance}

Return to the two draws. Take \(v\) from \(\nu_t\) and \(w\)
independently from \(\nu_u\). Both measures have support \(K\)
by Section~\ref{disintegrate}. How far can we raise the power
of \(1/d\) and still have a finite expectation? We also ask
what happens if we rotate the second point by \(b\in\T\)
before measuring the distance. Write
\[
            I_a(t,u;b)=\iint\frac{d\nu_t(v)\,d\nu_u(w)}
                                 {\|v-w-b\|_\T^a},\qquad a>0 .
\]
At \(b=0\) this is \(\E[d^{-a}]\), the mutual energy of order
\(a\). For almost every \(t\) the self-energy \(I_a(t,t;0)\)
is infinite at \emph{every} positive order. Indeed for a typical
first point \(x\) the contribution from the ball \(B_n(x)\)
alone is at least \(2^{na}\nu_t(B_n(x))\), which tends to
infinity by Theorem~\ref{typical}. Using two distinct measures
gives a sharp threshold at \(3/2\).

\begin{theorem}\label{energy}
For every \(t,u>0\) with \(t\ne u\),
\[
 I_a(t,u;0)<\infty\quad\Longleftrightarrow\quad
 0<a<3/2\quad\text{or}\quad (a=3/2\ \text{and}\ \gamma<-2).
\]
The divergent direction also holds for \(t=u\).

For every fixed translation \(b\in\T\), almost every pair \(t,u>0\)
satisfies \(I_a(t,u;b)<\infty\) for all \(0<a<4/3\).
For \(J\) a compact interval in \((0,\infty)\),
\(\int_{J^2}I_a(t,u;b)^{3/4}\,dt\,du\) is bounded independently
of \(b\) at each such order.
\end{theorem}

The exceptional pairs in the translated result may depend on \(b\).
For zero translation we can evaluate two Poisson integrals at
the same point. At most one of the two denominators in
\eqref{functions} can be small there. We use this separation
and compare each gap with its much larger parent interval.
The translated bound uses averaging in both parameters.

\subsection{Background and mechanism}

The family \eqref{law} is part of the one-parameter family associated
with an inner function in Clark's theory \cite{clark}. We use the
description by Poisson integrals and the disintegration formula of
Aleksandrov \cite[Proposition~1 and Section~2]{alex}, as presented by Ross \cite[Theorem~6.1]{ross} and Cima,
Matheson and Ross \cite[Section~1]{cmr}. For the spectral-shift
perspective on exponential transforms see Poltoratski
\cite[Section~3, (3.1)--(3.3)]{pol}. The question of finer scales within dimension
zero is well established in spectral theory. See, for instance,
Landrigan and Powell \cite[Sections~2 and~6]{lp} for general
families of Hausdorff gauges and rank-one perturbations.

Here we determine ball masses for a particular family. Two effects
explain the different thresholds. Every surviving point has a gap
within distance \(O(2^{-j})\) in each generation. A typical point
occasionally gets much closer because of long runs of like bits in
its address. The first observation gives a sum of \(j^\gamma\).
The second leads to the square of a sum of \(j^{\gamma/2}\).
We will see precisely where each sum enters.

\section{Disintegration over a half-circle of parameters}\label{disintegrate}

For \(z=x+iy\) write
\[
 P_y(s-x)=\impart\cot(\pi(s-z))
  =\frac{\sinh(2\pi y)}{\cosh(2\pi y)-\cos(2\pi(s-x))}.
\]
This has integral one and is comparable to
\(y/(y^2+\|s-x\|_{\T}^2)\) for \(0<y\le1/4\).
Thus \(\theta=\impart\ellg=\arg h\) lies in \((0,\pi)\),
and \(h(i\infty)=H_t(i\infty)=i\).
Since
\begin{equation}\label{mob}
           \impart H_t=\frac{(1+t^2)\impart h}{|h+t|^2},
\end{equation}
the imaginary part is positive and has mean one by periodicity
and harmonicity, or the mean value theorem on the disk
\(\zeta=e^{2\pi iz}\). Taking a weak limit of the corresponding
horizontal probability densities as \(y\downarrow0\) gives
\eqref{law} by the Poisson semigroup. Fourier coefficients give
uniqueness and the normalization at infinity fixes the real constant.
On the open complement of \(K\), \(h\) extends analytically with
positive real values, so \(\nu_t\) is supported on \(K\).

At almost every \(x\in K\) the boundary value \(\ellg(x)\) exists
and has imaginary part \(\pi\). The imaginary part follows by
Lebesgue differentiation. For convergence of the real part, express
the integral as the one over the hull minus those over the gaps.
The hull has finite boundary values away from its endpoints by
integration of the cotangent. For a gap of length \(g\), at distance
\(d\) from \(x\in K\), its integral in absolute value is bounded
uniformly at small heights by \(O(g+\log(1+g/d))\).
Indeed integrate the reciprocal-distance bound from either end of
the gap. The integral of this majorant over \(K\) is
\(O(g\log(2/g))\), summable over all gaps by \eqref{lengths}.
Dominated convergence now applies at almost every \(x\).
Consequently \(h\) has finite negative boundary values almost
everywhere on \(K\). The disk function
\(\phi=(h-i)/(h+i)\) is inner, meaning that it is bounded by one
and has modulus one at almost every boundary point. In the usual
Clark parametrization \(\nu_t\) corresponds to
\(\alpha=(t+i)/(t-i)\), since \(H_t=i(\alpha+\phi)/(\alpha-\phi)\).

In fact \(\supp\nu_t=K\) for every \(t>0\). Otherwise some open
arc meeting \(K\) has zero \(\nu_t\)-mass. There \(H_t\) extends
analytically with real boundary values by \eqref{law}. The arc
contains a construction interval and thus a positive length of
\(K\). Choose a point there with finite negative boundary value
of \(h\). This value cannot equal \(-t\), since
\(H_t=t-(1+t^2)/(h+t)\) stays finite. The same formula gives
\(H_t\ne t\) at the point. Hence \(h=(1+tH_t)/(t-H_t)\) extends
across the point and stays negative on a smaller arc, contrary
to its positivity on the dense gaps.

\begin{lemma}\label{conditioning}
Let \(X\) have law \(2\ind_K\,dx\) and \(T=-h(X)\).
Then \(T\) has density \(2/(\pi(1+t^2))\) on \(t>0\) and
the conditional law of \(X\) given \(T=t\) is \(\nu_t\) almost everywhere.
\end{lemma}
\begin{proof}
For continuous compactly supported \(a\) on \((0,\infty)\), integrate
\eqref{mob} against \(a(t)dt/(\pi(1+t^2))\). Writing \(h=u+iv\)
gives
\[
             \int_0^\infty\frac{a(t)v}{\pi((u+t)^2+v^2)}\,dt .
\]
This is bounded by \(\|a\|_\infty\) and tends almost everywhere
to \(\ind_K(x)a(-h(x))\), extending \(a\) by zero.
Multiply by a continuous test of \(x\) and integrate. On the
\eqref{law} side Poisson integration of this test converges uniformly.
After normalization the resulting identity is
\[
 \E[f(X)a(T)]
   =\int_0^\infty a(t)\int_\T f(x)\,d\nu_t(x)\frac{2\,dt}{\pi(1+t^2)} .
\]
Taking \(f=1\) proves the marginal statement and the general identity
gives the conditioning. The measures depend weakly continuously on
\(t\), by uniqueness of their Poisson integrals and compactness.
\end{proof}

Hence in Theorem~\ref{typical} we can sample \(X\) first, use its
independent address bits and only then choose \(t=-h(X)\). This observation is equivalent
to knowing the circular Hilbert transform of \(\ind_K\) at \(X\).
Indeed \(\log t=-\pi\,\mathrm{p.v.}\int_K\cot(\pi(X-s))\,ds\),
by subtracting the absolutely convergent complementary integral
from the principal value zero on the full circle.
The address bits need not be independent at any fixed parameter.

\section{The cost of nearby gaps}\label{nearby}

At \(T=-h(X)\) the denominator in \eqref{mob} tends to zero.
Its rate of decrease depends on the gaps near \(X\). To see
the relevant scale, ask when the estimate \(g_j/d^2\) for
a single gap exceeds a large number \(v\). The distance \(d\)
must be less than \(\sqrt{g_j/v}\). There are \(2^{j-1}\) such
gaps, so the resulting probability bound is of order
\(j^{\gamma/2}/\sqrt v\). Summing these bounds through level
\(n\) and asking when the sum reaches one suggests the square
of \(\sum_{j\le n}j^{\gamma/2}\). We first bound the combined
effect of all gaps, then find one gap that gives the right
order on the logarithmic scale.

Put \(y=2^{-n}\), \(A_n=1+\sum_{j\le n}j^{\gamma/2}\).
We will estimate the change of the logarithm and the angular
deficit \(\pi-\theta\) together. This controls both numerator and
denominator in \eqref{mob} at the parameter selected by \(X\).

\begin{lemma}\label{upper}
Almost surely, if \(A_n\to\infty\),
\[
             |\ellg(X+iy)-\ellg(X)|\le y A_n^{2+o(1)} .
\]
When \(A_n\) stays bounded the right hand side can be replaced
by \(O_X(y)\).
\end{lemma}
\begin{proof}
Let \(d_j\) be the distance from \(X\) to the nearest gap of generation
\(j\). Since at most \(2^j\) endpoints contribute,
\(\Prob(d_j<u2^{-j})\ll u\). By summing over the gaps in order
of distance, their total inverse-square integral is bounded by
\[
 Z_j=Cj^\gamma(1+4^{-j}d_j^{-2}).
\]
Indeed the nearest intervals cost \(O(g_jd_j^{-2})\) and the others
are separated on the scale \(2^{-j}\), contributing
\(O(g_j 4^j\sum_{k\ge1}k^{-2})\). Thus
\(\Prob(Z_j>v)\ll\min(1,j^{\gamma/2}/\sqrt v)\).
No independence of the \(Z_j\) is needed.

For any \(\epsilon>0\) take \(M=A_{2n}^{2+\epsilon}\).
By a union bound and Markov's inequality applied after truncation,
\[
   \Prob\left(\sum_{j\le2n} Z_j>M\right)
    \le \sum_{j\le2n}\Prob(Z_j>M)
       +M^{-1}\sum_{j\le2n}\E\min(Z_j,M)
    \ll A_{2n}/\sqrt M .
\]
If \(A_n\to\infty\), apply Borel--Cantelli at the first \(n\)
where \(A_n\) crosses each successive power of two.
The ratios \(A_{2n}/A_n\) are bounded and \(A_{n+1}/A_n\to1\).
Monotonicity between crossings gives \(\sum_{j\le2n}Z_j\le
A_n^{2+o(1)}\) almost surely, taking countably many \(\epsilon\).
For bounded \(A_n\) we have \(\sum_j\E\min(Z_j,1)<\infty\), and
the finitely many terms exceeding one are finite almost surely,
so \(\sum Z_j<\infty\).

The derivative of the cotangent kernel with respect to height is
bounded by a constant times inverse squared circular distance.
This gives the assertion for gaps through \(2n\), including the
hull term at cost \(O_X(y)\). For later gaps the boundary
majorants in Section~\ref{disintegrate} have total expectation
\(O_\gamma(2^{-2n}(1+n)^{|\gamma|+2})\) at both heights.
Markov and summation show that their contribution is \(O(y)\)
almost surely for all large \(n\).
\end{proof}

\begin{lemma}\label{lower}
For almost every \(X\) sampled as in Lemma~\ref{conditioning},
\[
 \frac{\pi-\theta(X+iy)}{y}\ \ge\
 \begin{cases}
       n^{2+\gamma-o(1)},&\gamma>-2,\\
       (\log n)^{2-o(1)},&\gamma=-2.
 \end{cases}
\]
For every \(\gamma\) the ratio is bounded below by a positive constant.
\end{lemma}
\begin{proof}
The complement of the hull alone gives the constant. A right turn
at level \(j\) followed by \(l\) left turns puts the point within
\(O(2^{-j-l})\) of the right endpoint of the level-\(j\) gap.
If \(g_j\ll 2^{-j-l}\) and \(j+l\le n\), then the whole gap is
close enough that its contribution to the displayed ratio is
\begin{equation}\label{gain}
              \gg g_j4^{j+l}\gg j^\gamma4^l .
\end{equation}
This follows by integrating \(P_y/y\) over that gap.

Fix \(0<\epsilon<1\). For \(\gamma>-2\) use disjoint blocks
starting between \(n/4\) and \(n/2\), looking for one followed by
\(l=\lfloor(1-\epsilon)\log_2 n\rfloor\) zeros.
The chance of no such pattern is at most
\(\exp(-c n^\epsilon/\log n)\), summable in \(n\).
The conditions of \eqref{gain} hold for large \(n\), so the gain is
\(\gg n^{2+\gamma-2\epsilon}\) eventually almost surely.

At \(\gamma=-2\) this argument misses the logarithm. We need
a range of scales, and testing just disjoint blocks would lose
too many chances. First take \(n=2^{2^a}\), \(a\) a positive integer.
At \emph{each} starting place \(n^{1/4}\le j\le n^{1/2}\)
test for one followed by
\[
          l_j=\left\lfloor\log_2 j+
                         (1-\epsilon)\log_2\log n\right\rfloor
\]
zeros. The expected number of successes is at least
\[
               c\sum_{n^{1/4}\le j\le n^{1/2}}
                  \frac1{j(\log n)^{1-\epsilon}}
                       \gg(\log n)^\epsilon .
\]
Two overlapping tests at distinct starts cannot both succeed,
since the later one requires a one among the earlier zeros.
Disjoint tests are independent. Thus the variance is at most
the mean. Chebyshev bounds the failure probability by
\(O((\log n)^{-\epsilon})\), summable in \(a\).
A successful gap gives \(\gg(\log n)^{2-2\epsilon}\) in
\eqref{gain}. This same gap works at every finer depth through
\(n^2\), the next member of the sequence, where the logarithm of
the depth has increased by a factor at most two.
Let \(\epsilon\) decrease to zero along a countable sequence.
\end{proof}

\section{Point masses and small balls}\label{balls}

The link from the transform to point masses is especially direct
with our normalization.
\begin{equation}\label{atom}
         \lim_{y\downarrow0} y\impart H_t(x+iy)=\nu_t(\{x\})/\pi .
\end{equation}
Indeed \(yP_y\) is bounded and tends to zero off its center, with
central value tending to \(1/\pi\). Apply dominated convergence.

\begin{proof}[Proof of Theorem~\ref{typical}]
Take \(T=-h(X)\). In the divergent cases the upper and lower
lemmas, together with \(A_n\asymp n^{1+\gamma/2}\) for \(\gamma>-2\)
and \(A_n\asymp\log n\) at equality, give
\[
     \impart h(X+iy)=y A_n^{2+o(1)},\qquad
         |h(X+iy)+T|=y A_n^{2+o(1)} .
\]
For the first assertion use \(|h|\sin\theta\) with
\(|h|\to T>0\) and \(\theta\to\pi\). The second quantity is
at least the first and its upper bound follows by exponentiation
in Lemma~\ref{upper}. Hence \eqref{mob} gives
\[
                   y\impart H_T(X+iy)=A_n^{-2+o(1)} .
\]
Since \(yP_y\) is bounded below on \(B_n(X)\), this bounds the
ball mass above. To get the lower bound, evaluate at height
\(y'=2^{-n-\lceil (|\gamma|+5)\log_2 n\rceil}\).
The part of \(y'\impart H_T\) outside \(B_n(X)\) is at most
\(O((y'/y)^2)\), negligible compared with the displayed estimate
at the new depth. On the ball the scaled kernel is bounded.
Since \(A_{n+O(\log n)}\sim A_n\), this proves the mass formula.
If \(A_n\) is bounded, the denominator in \eqref{mob} is
\(O_X(y^2)\), and its numerator is \(\gg_X y\) by the last part
of Lemma~\ref{lower}. Now \eqref{atom} gives an atom.

Lemma~\ref{conditioning} passes these conclusions to almost every
parameter and then almost every point for that parameter.
In the atomic case the countable set of atoms has full mass
and is therefore dense in \(K\).
In the other cases the masses tend to zero, yet are eventually
at least \(n^{-C}\) at typical points for some fixed \(C\).
At each depth take a maximal disjoint family of such balls.
At most \(n^C\) occur and their triples cover the eligible centers.
The limsup of these covers has Hausdorff dimension zero by summing
the positive powers of the diameters, and carries full measure.
\end{proof}

\section{Which parameters admit an atom?}\label{exceptional}

We first identify all possible atom locations. The next step is
to measure the size of the corresponding set of \emph{parameters}.
A boundary map need not preserve dimension. We will control its
change even between points separated by infinitely many gaps.

\subsection{A pointwise test}

For an atom, \(\impart H_t(x+iy)\) has to grow on the scale
\(1/y\). The pole suggests two tests. The observation at \(x\)
must equal \(t\), and the vertical change of \(h\) must be
small enough that \(h+t\) stays of order \(y\). The next
integrals measure the slope and the boundary value using
only the missing arcs.

Write \(U=\T\setminus K\). For \(x\in K\) put
\[
 S(x)=\pi^2\int_U\frac{ds}{\sin^2(\pi(s-x))},\qquad
 A(x)=-\pi\int_U\cot(\pi(s-x))\,ds,\qquad T(x)=e^{A(x)},
\]
using the last two definitions wherever the integral converges
absolutely. This holds if \(S(x)<\infty\) by Cauchy--Schwarz,
and also at almost every \(x\in K\) by the gap majorants in
Section~\ref{disintegrate}. There \(T(x)=-h(x)\) in the boundary
sense. The following is the atom criterion for Clark measures
\cite[Theorem~9.1]{ross} expressed directly in terms of our gaps.

\begin{lemma}\label{pointtest}
For \(x\in K\) and \(t>0\), the measure \(\nu_t\) has an atom at
\(x\) exactly when \(S(x)<\infty\) and \(t=T(x)\). Its mass is then
\[
                   \nu_t(\{x\})=\frac{\pi(1+t^2)}{tS(x)}.
\]
\end{lemma}
\begin{proof}
By \eqref{mob} and \(|h|^2+t^2\ge2t|h|\),
\begin{equation}\label{halfangle}
       \impart H_t\le\frac{1+t^2}{2t}
          \frac{\sin\theta}{1+\cos\theta}
                \ll_t\frac1{\pi-\theta}.
\end{equation}
An atom forces \((\pi-\theta(x+iy))/y\) to remain bounded by
\eqref{atom}. This quotient is the integral over \(U\) of
\(\pi P_y(s-x)/y\), giving finite \(S(x)\) by Fatou's lemma.

Conversely subtract the integral on \(U\) from the full-circle
logarithm \(i\pi\). The absolute height derivative of the kernel
including its factor \(\pi\) is at most
\(\pi^2/\sin^2(\pi(s-x))\). For finite \(S(x)\) we therefore have
\[
 \ellg(x+iy)=A(x)+i\pi-iyS(x)+o(y),\qquad
 h(x+iy)=-T(x)+iyT(x)S(x)+o(y).
\]
Since the exterior of the hull gives \(S(x)>0\), substitution in
\eqref{mob} and \eqref{atom} gives the formula at \(t=T(x)\)
and zero mass for all other parameters.
\end{proof}

As a normalization check, temporarily take \(K=[0,1/2]\) with
no internal gaps. Direct integration gives \(h(z)=-\cot(\pi z)\).
At the unique point \(x\in(0,1/2)\) with \(t=\cot(\pi x)\),
the integral on the complementary half-circle gives
\(S(x)=\pi(t+1/t)\). The formula gives mass one.

At every \(x\in K\) in our Cantor construction the central gap of the parent in generation
\(j\) lies within \(O(2^{-j})\). At \(y=2^{-n}\) this gives
\[
       \frac{\pi-\theta(x+iy)}y\gg\sum_{j\le n}j^\gamma .
\]
Thus for \(\gamma\ge-1\) there is no atom anywhere. Moreover
\eqref{halfangle} and the ball bound from Section~\ref{balls} give
\(\nu_t(B_n(x))\ll_t(\sum_{j\le n}j^\gamma)^{-1}\) on \(K\).

\subsection{Passing from locations to parameters}

The idea of dividing a boundary map into pieces with two-sided
slope bounds occurs for rank-one perturbations in del Rio,
Makarov and Simon \cite[proof of Lemma~3.1]{dms}. Del Rio,
Jitomirskaya, Last and Simon \cite[Theorem~5.1 and Section~6,
Example~4]{djls} use this principle to compare the dimensions of
sets of eigenvalues and parameters. Here the exterior arc
provides a uniform lower bound on the absolute slope of the
finite part. We prove the comparison and then place large sets
inside \emph{each} prescribed parameter interval.

Let \(U_{\le J}\) consist of the exterior arc and the gaps through
generation \(J\), and \(U_{>J}=U\setminus U_{\le J}\). Use these
subscripts to restrict integrals. Put \(c=\pi^2(1-D)>0\).
For positive integers \(J,k\) consider
\[
 E_{J,k}=\{x\in K:\dist(x,U_{\le J})\ge 1/k,\ S_{>J}(x)\le c/2\}.
\]
These sets are compact by Fatou's lemma. Their union is exactly
\(\{S<\infty\}\) in \(K\), since finite cost excludes gap endpoints.

For two distinct points \(x,x'\in E_{J,k}\), the cotangent
difference identity and Cauchy--Schwarz give
\[
 \frac{|A_{>J}(x)-A_{>J}(x')|}{|x-x'|}
 \le\pi^2\int_{U_{>J}}\frac{ds}
 {|\sin(\pi(s-x))\sin(\pi(s-x'))|}
 \le\sqrt{S_{>J}(x)S_{>J}(x')}\le c/2 .
\]
This uses only the two endpoints. Differentiation on the segment
would encounter the small gaps. For \(|x-x'|<1/(2k)\), the
finite part \emph{can} be differentiated throughout the segment.
Its derivative is \(-S_{\le J}\), at most \(-c\) and bounded in
absolute value in terms of \(k\). Hence \(A\) is bi-Lipschitz
on each sufficiently short piece of \(E_{J,k}\). It is bounded
there by Cauchy--Schwarz, so \(T\) is bi-Lipschitz there too.

Covering by finitely many short closed intervals for each \(J,k\)
gives countably many compact pieces. Each image is nowhere dense,
since a homeomorphic image of a compact totally disconnected set
contains no interval. By Lemma~\ref{pointtest} their union is
\(\mathcal E\). Moreover \(T\) preserves Hausdorff dimension on
every subset of \(\{S<\infty\}\), by countable stability of dimension.

\subsection{Prescribing both the location and the parameter}

Assume \(\gamma<-1\). Fix a nonempty open parameter interval \(I\) and
an open arc \(O\) meeting \(K\). By full support and
Lemma~\ref{conditioning}, the event \(X\in O,\ T(X)\in I\) has
positive probability. Choose \(x\) there satisfying
\[
                  R(x)=\int_U\|s-x\|_\T^{-1}\,ds<\infty .
\]
This holds almost everywhere on \(K\) by the gap majorants of
Section~\ref{disintegrate}, obtained by integrating reciprocal
distance. We do not assume \(S(x)<\infty\).

Keep the first \(n\) turns of \(x\) to stay near our chosen
point. How can we force the slope to be finite without sacrificing
dimension or moving the observation outside \(I\)? A run of
\(l\) like turns towards a gap can multiply the slope estimate
by \(4^l\), as in \eqref{gain}. A logarithmic limit on run
lengths costs only a power of the generation, and for
\(\gamma<-1\) we can afford a small power. We restart the
blocks at the cut so that even the first few turns keep us
away from the ends of the chosen interval, independently
of \(n\).

Choose \(\delta>0\)
with \(\gamma+4\delta<-1\). After the prefix use successive
blocks of lengths
\[
                       b_k=3+\lfloor\delta\log_2 k\rfloor,
                             \qquad k=1,2,\ldots .
\]
Start each block with zero and end it with one. Leave the other
bits free. Call the resulting compact set \(F_n\). For fixed
\(n\), a prefix of length \(l\) specifies \(l-o(l)\) free
bits since \(b_k\to\infty\). Thus the fair law on the free
bits gives each such prefix mass at most \(2^{-l+o(l)}\).
A ball of radius \(2^{-l}\) meets boundedly many level-\(l\)
intervals because each has length at least \(2^{-l-1}\).
The mass distribution principle gives \(\dim_H F_n=1\).

If the first bit after level \(j\ge n\) is in block \(k\),
the next \(b_k+b_{k+1}\le6+2\delta\log_2(j+3)\) bits include
both directions. They leave a whole interval of this finer
generation on either side of each \(x'\in F_n\). The distance
from \(x'\) to the ends of its level-\(j\) interval is therefore
\(\gg_\delta 2^{-j}(j+3)^{-2\delta}\). By the gap spacing
estimate of Lemma~\ref{upper},
\[
         \sup_{x'\in F_n}S_{>n}(x')\ll_\delta
                         \sum_{j>n}j^{\gamma+4\delta}=o(1).
\]

The first block always has length three. Thus the margin at
level \(n\) itself is at least \(2^{-n-4}\), uniformly in \(n\).
For \(s\in U_{\le n}\) we have
\(\|s-x\|_\T\le\|s-x'\|_\T+2^{-n}\le17\|s-x'\|_\T\).
This supplies an integrable majorant for the cotangent on
\(U_{\le n}\) using only \(R(x)<\infty\).
On \(U_{>n}\) the integral tends to zero at \(x\) by integrability,
and uniformly on \(F_n\) by Cauchy--Schwarz and the bound just
proved. Dominated convergence along any sequence \(x'\in F_n\)
now gives \(\sup_{F_n}|A(x')-A(x)|\to0\).

For one sufficiently large \(n\) we therefore have
\(F_n\subset O,\ T(F_n)\subset I\) and \(S_{>n}\le c/2\) on
\(F_n\). The whole segment between any two of its points stays
at least \(2^{-n-4}\) from \(U_{\le n}\). The preceding slope
comparison makes \(T\) bi-Lipschitz on this entire compact set.
Also \(S\) is bounded there, so Lemma~\ref{pointtest} and
\(t+1/t\ge2\) give a uniform positive lower bound for the
atom masses. The set \(T(F_n)\) proves Theorem~\ref{all}.

\newpage
\section{The sharp threshold without translation}\label{sharpenergy}

For two distinct observations, how often can the two points
lie close together? Smooth both measures at scale \(y\).
The product of the smoothed densities is large where both
measures concentrate in the same small arc. Integrating these
products over all scales recovers the mutual energy. The distinct
poles at \(-t\) and \(-u\) will then give a bound that is
unavailable for a single measure.

Let \(W_t(x,y)=P_y*\nu_t(x)=\impart H_t(x+iy)\) and
\(V(x,y)=P_y*\ind_U(x)=1-\theta(x+iy)/\pi\).
We suppress the spatial argument when it is fixed.
For \(0<a<2\), the Poisson semigroup and Tonelli's theorem give
\begin{equation}\label{poissonenergy}
 I_a(t,u;0)\asymp_a\int_0^{1/8} y^{-a}
              \int_\T W_t(x,y)W_u(x,y)\,dx\,dy .
\end{equation}
Indeed the kernel for a pair at distance \(d\) is
\(\int_0^{1/8} y^{-a}P_{2y}(d)\,dy\asymp_a d^{-a}\)
by rescaling \(y\) by \(d\), with both sides infinite at zero.
The same comparison holds with one measure replaced by length on \(U\).

\subsection{Where the critical exponent comes from}

For \(t\ne u\), the larger of \(|h+t|,|h+u|\) is
\(\gg_{t,u}1+|h|\), by separation on a bounded range and the
triangle inequality outside it. Since
\(\impart h=|h|\sin(\pi V)\), equation~\eqref{mob} gives
\(\min(W_t,W_u)\ll_{t,u} V\). Thus \(W_t W_u\ll_{t,u} V(W_t+W_u)\)
and
\begin{equation}\label{mutualbound}
 I_a(t,u;0)\ll_{t,u,a} Q_a(t)+Q_a(u),\qquad
 Q_a(t)=\int_K\int_U\|v-s\|_\T^{-a}\,ds\,d\nu_t(v).
\end{equation}
For \(1<a<2\), averaging \(Q_a(t)\) using Lemma~\ref{conditioning}
gives twice the same integral with \(dv\) on \(K\). Each gap of
length \(g\) costs \(O_a(g^{2-a})\), by integrating the
\((1-a)\)-th power of the distance to the nearer endpoint.
The series governing this bound is
\begin{equation}\label{gapseries}
        \sum_j 2^j g_j^{2-a}
              \asymp_a\sum_j2^{(2a-3)j}j^{\gamma(2-a)} .
\end{equation}
It converges below \(3/2\) and at \(3/2\) exactly for
\(\gamma<-2\). Averaging leaves open what happens for any
particular \(t\). We next recover the same bound at every \(t\).

\subsection{Comparing a gap with its parent}

For a large generation \(j\) put \(r=2^{-j}\) and \(g=g_j\).
The centers \(c_G\) of its gaps are separated by at least \(r\).
Write \(G\sim j\) for these gaps. At height \(r\), for every \(t>0\),
\begin{equation}\label{coarsesum}
              \sum_{G\sim j} W_t(c_G,r)\ll 1/r .
\end{equation}
Indeed the Poisson kernel changes by a bounded factor on shifting
its center by at most \(r/4\). Average over the disjoint intervals
of this radius and use that \(\nu_t\) is a probability.

To see what we need at smaller heights, consider the part of
\(Q_a(t)\) with \(s\) in a gap \(G\) and \(v\) at distance
between \(y\) and \(2y\) from its center, where \(2g\le y\le r\).
The integration over \(s\) contributes at most \(O_a(gy^{-a})\).
The ring of possible \(v\)'s has mass \(O(yW_t(c_G,y))\)
because \(P_y\gg1/y\) there. Summing over the gaps gives the bound
\[
                O_a\Big(g y^{1-a}\sum_{G\sim j}W_t(c_G,y)\Big).
\]
If the sum were still \(O_t(1/r)\), summing over dyadic \(y\)
for \(a>1\) would give \(O_{a,t}(g^{2-a}/r)\), exactly the term
in \eqref{gapseries}. Direct sampling gives only \(O(1/y)\).

We recover the desired estimate with one extra term. It involves
a product of smoothed densities back at height \(r\). As in
\eqref{poissonenergy}, such a product can be controlled by an
energy. Here an energy of \emph{lower} order will suffice.

\begin{lemma}\label{sample}
For \(g\le y\le r\) and fixed \(t>0\),
\[
 \sum_{G\sim j}W_t(c_G,y)
 \ll_t \frac1r+\frac{y}{g}
                 \sum_{G\sim j} V(c_G,r)W_t(c_G,r).
\]
\end{lemma}
\begin{proof}
Fix a center. Write \(A_y=\realpart\ellg(c_G+iy)\),
\(V_y=V(c_G,y)\), and \(\epsilon=g/y\). Estimating the contributions inside and outside the parent
separately gives
\begin{equation}\label{scales}
 \epsilon\ll V_y\ll\epsilon+(y/r)V_r,\qquad
 |A_y-A_r|\ll\epsilon+V_r,\qquad 1-V_r\gg1 .
\end{equation}
The gap itself gives the lower bound for \(V_y\). The total
length of the complement inside its parent is
\(\sum_{i\ge j}2^{i-j}g_i\ll g\), so this part contributes
\(O(g/y)\) to either kernel at height \(y\) and \(O(g/r)\)
at height \(r\). Outside the parent the distance \(d\) to
\(c_G\) is at least \(r/2\). There \(P_y\ll(y/r)P_r\) and the
cotangent changes by \(O(r/d^2)=O(P_r)\), by its height
derivative. Use the complement formula for \(A_y\). Finally
the parent contains \(K\)-length \(r\) within distance \(2r\),
giving \(1-V_r\gg1\).

Fix a gap center and vary the parameter. A small denominator
in \eqref{mob} requires \(h\) to be close to \(-t\). To
compare \(t\) with \(|h|\), take logarithms. After dividing
by \(\cosh(\log t)\), the density has a peak centered at
\(\log t=A_y\). Its width is controlled by \(V_y\), which is
at least a constant times \(\epsilon=g/y\). This minimum
scale is common to the whole generation.

Use logarithmic parameters \(v=\log t\) and put
\(k_b(w)=b/(b^2+w^2)\) for \(b>0\). Directly from \eqref{mob},
\begin{equation}\label{logparameter}
 W_{e^v}(c_G,y)=
 \frac{\cosh v\,\sin(\pi V_y)}
      {\cosh(A_y-v)-\cos(\pi V_y)}
             \ll_t k_{V_y}(A_y-v).
\end{equation}
At height \(r\) we also have
\(W_{e^w}(c_G,r)\gg_C k_{V_r}(A_r-w)\)
when \(|A_r-w|\le C\), by the last part of \eqref{scales}
and \(\cosh w\ge1\).

We want to control the fine density at our \emph{fixed}
parameter. A broad peak at the coarse height \(r\) may be too
low there. We can allow for this by comparing the widths. A
narrow peak may miss the parameter altogether. In that case
we will use its integral over nearby parameters.

If \(V_r\ge\epsilon\), the change of center is \(O(V_r)\) and
\(\epsilon\ll V_y\ll V_r\). When \(|A_y-v|>1\), equation~\eqref{logparameter}
gives \(O_t(1)\) per center, hence \(O_t(1/r)\) in total. Otherwise \(|A_r-v|\ll1\) and
\[
 \frac{k_{V_y}(A_y-v)}{k_{V_r}(A_r-v)}
 \ll\frac{V_y}{V_r}+\frac{V_r}{V_y}\ll\frac{V_r}{\epsilon}.
\]
This gives the second term of the lemma after summing.

If \(V_r<\epsilon\), the wider kernel at height \(y\) can be
bounded by averaging the narrower one over nearby parameters.
Indeed \(V_y\asymp\epsilon\) and \(|A_y-A_r|\ll\epsilon\), so
\[
 W_t(c_G,y)\ll_t k_\epsilon(A_r-v)
    \ll \int_\R k_\epsilon(w-v) W_{e^w}(c_G,r)\,dw .
\]
For the last inequality restrict to \(|w-A_r|\le V_r\).
There the first factor is comparable to \(k_\epsilon(A_r-v)\)
and the second is \(\gg1/V_r\). Extend each integral back to
the whole line by positivity. The kernel \(k_\epsilon(w-v)\)
is now common to all centers, though their \(V_r\)'s differ.
Sum first at fixed \(w\), using \eqref{coarsesum} at each
\(e^w\) and \(\int_\R k_\epsilon=\pi\).
\end{proof}

\subsection{Improving a finite energy estimate}

Here \(b\) denotes a lower energy order. The extra term of
Lemma~\ref{sample} grows with \(y\). At larger distances we
shall use the spacing of the centers alone. We will choose a
distance \(R\) where we can switch between the two estimates.

Suppose \(Q_b(t)<\infty\) for some \(0<b<2\).
As in \eqref{coarsesum}, the product of the two Poisson integrals
also changes by only a bounded factor on the small intervals.
Thus
\begin{equation}\label{costsum}
 \sum_{G\sim j}V(c_G,r)W_t(c_G,r)
 \ll r^{-1}\int_\T V(x,r)W_t(x,r)\,dx
 \ll_b r^{b-2}Q_b(t).
\end{equation}
The last bound uses \(P_{2r}(d)\ll_b r^{b-1}d^{-b}\).

Fix \(1<a<2\). For an intermediate distance \(2g<R<r\), the
contribution of generation \(j\) to \(Q_a(t)\) is at most a
constant depending on \(a,b,t\) and the construction times
\begin{equation}\label{upgrade}
              \frac{g^{2-a}}r+gR^{-a}+R^{2-a}r^{b-2}Q_b(t).
\end{equation}
We prove this by separating three distances from the center of a gap.

\emph{Within \(2g\).}
On every open gap, \(h>0\) and \(-1/t<H_t<t\). Differentiating
\eqref{law} there gives
\(H_t'(s)=\pi\int_K\csc^2(\pi(v-s))\,d\nu_t(v)\).
Integrating first on compact subintervals and then exhausting
the gap gives
\[
 \int_G\int_K\|v-s\|_\T^{-2}\,d\nu_t(v)\,ds
               \le\pi\int_G H'_t(s)\,ds\le\pi(t+1/t).
\]
For \(\|v-c_G\|_\T\le2g\) the pair distance is at most \(3g\).
Multiply by \((3g)^{2-a}\) and sum over \(O(1/r)\) gaps.
The same derivative estimate handles the exterior and any fixed
finite number of early gaps.

\emph{Beyond \(R\).}
For fixed \(v\), the bounded number of
nearest centers at distance at least \(R\) costs \(O_a(gR^{-a})\).
The others cost \(O_a(g r^{-a}\sum_{k\ge1} k^{-a})\) by spacing,
which is absorbed in the same bound.

\emph{Between \(2g\) and \(R\).}
At distances between \(y\) and \(2y\) from \(c_G\) with
\(2g\le y<R\), the pair distance is comparable to \(y\).
The measure of the ball of radius \(2y\) is
\(O(yW_t(c_G,y))\). Thus by Lemma~\ref{sample} and
\eqref{costsum} the full generation costs at this scale
\[
 \ll_{a,b,t} g y^{1-a}\sum_{G\sim j}W_t(c_G,y)
       \ll_{a,b,t} \frac{g y^{1-a}}r+y^{2-a}r^{b-2}Q_b(t).
\]
Sum at \(y=2g,4g,\ldots\) up to \(R\). The first term is largest
at the bottom and the second at the top. This proves \eqref{upgrade}.

Now take \(R=r^\beta\) with \(1<\beta<2\). The first term of
\eqref{upgrade} gives exactly the series \eqref{gapseries}.
The remaining terms are summable whenever
\begin{equation}\label{step}
                 2-\beta a>0,\qquad \beta(2-a)+b-2>0 .
\end{equation}
We know \(Q_{9/10}(t)<\infty\) by integrating over the entire
circle in the length variable. Why not go directly to \(3/2\)?
For \(1<\beta<2\), the two inequalities require
\[
                    \frac{2-b}{2-a}<\beta<\frac2a .
\]
With \(b=9/10\) and \(a=3/2\) this would mean both
\(\beta>11/5\) and \(\beta<4/3\). Once \(b\) reaches \(7/5\),
the lower bound drops to \(6/5\). The following three steps
leave room on both sides.
\[
 \begin{array}{c|c|c|cc}
 b&a&\beta&2-\beta a&\beta(2-a)+b-2\\ \hline
 9/10&5/4&3/2&1/8&1/40\\
 5/4&7/5&4/3&2/15&1/20\\
 7/5&3/2&5/4&1/8&1/40
 \end{array}
\]
In the last row decreasing \(a\) preserves both strict inequalities.
Thus every \(Q_a(t)\) is finite for \(0<a<3/2\) and also at
\(3/2\) when \(\gamma<-2\), by \eqref{gapseries} and monotonicity.
Equation~\eqref{mutualbound} proves the upper assertion for
every distinct pair.

\subsection{Why the same series forces divergence}

The upper estimate suggests a place to look for the matching
lower bound. Over a gap of length \(g\), a rectangle of width
and height \(g\) at height comparable to \(g\) contributes
\(\gg g^{2-a}\) to \eqref{poissonenergy} if both smoothed
densities stay bounded below there. At this height the Poisson
kernel sees enough of both the gap and \(K\) to control the
argument of \(h\). To control its magnitude we will use one
well-chosen point of the parent interval.

We show that a fixed positive fraction of the gaps in every large
generation contribute to \eqref{poissonenergy} for \emph{all}
parameters. Recall \(R(v)=\int_U\|s-v\|_\T^{-1}\,ds\) from
Section~\ref{exceptional}. This time choose \(C\) so that
\(R(v)\le C\) on more than half of \(K\) in length.
At least half of the generation-\((j-1)\) parents contain such
a point \(v\), since their \(K\)-lengths are equal.

For \(x\) in the central gap \(G\) of such a parent and
\(g\le y\le2g\), the real part of \(\ellg(x+iy)\) is bounded
uniformly. Indeed the portion of \(U\) inside the parent has length
\(O(g)\) and the kernel is \(O(1/y)\). Outside the parent
\(\|x-s\|_\T\ge r/2\) and \(\|x-v\|_\T\le2r\), so the
absolute integral is \(O(R(v))\) by comparison of distances.
Consequently \(|h(x+iy)|\asymp1\).

The same gap gives \(V(x,y)\gg1\). To bound \(1-V(x,y)\)
from below take a level \(\lceil\log_2(1/g)\rceil\) construction
interval adjoining an endpoint of \(G\). Its \(K\)-length is
comparable to \(g\), and it lies within \(2g\) of \(x\).
Hence \(\sin(\pi V(x,y))\gg1\), and \eqref{mob} gives
\(W_t(x,y)\gg_t1\) for every \(t>0\).

The rectangles \(G\times[g,2g]\) used here are disjoint even
between generations because their spatial gaps are disjoint.
Their contributions to \eqref{poissonenergy} sum to at least
a positive constant times \eqref{gapseries}. This proves divergence
for \(3/2<a<2\) and, when \(\gamma\ge-2\), also at \(3/2\).
Larger orders follow by monotonicity. No part of this lower
bound requires \(t\ne u\).

\section{Mutual energy at a prescribed translation}

A translation makes us compare the two denominators at different
spatial points. Both can now be small, even at distinct parameters.
We return to averaging in the parameters, this time separately
for the two laws. We use a fractional moment to reduce the effect
of a large value in one short interval of parameters. After the
two cell lists are paired, Cauchy--Schwarz doubles the exponent
\(1-s\) of the gap contribution. We choose \(s=3/4\) to leave
a square root, for which the endpoint sums below cost only a
logarithm per gap.

\begin{proof}[Translated assertion of Theorem~\ref{energy}]
Put \(r=2^{-n}\), and use the half-open dyadic cells \(I\) of
length \(r\) meeting \(K\). Choose \(x_I\in I\cap K\), and let
\(V_I\) be the Poisson integral of \(\ind_{\T\setminus K}\)
at \(x_I+ir\). For \(s=3/4\) and compact \(J\subset(0,\infty)\),
\begin{equation}\label{cell}
              \int_J\nu_t(I)^s\,dt\ll_J r^s V_I^{1-s}.
\end{equation}
Indeed write \(h(x_I+ir)=a_0+ib_0\).
By \eqref{mob}, \(\nu_t(I)\ll_J r b_0/((a_0+t)^2+b_0^2)\).
For \(\min J/2\le |h|\le2\max J\) integrate the \(s\)-th power
over the whole real line after bounding the numerator constant.
As \(2s>1\) the result is \(O_J(r^s b_0^{1-s})\), and
\(b_0=|h|\sin(\pi V_I)\ll_J V_I\).
Outside this range \(|h+t|\gg_J\max(1,|h|)\), giving
\(O_J(r^sV_I^s)\), also sufficient.

We claim for some finite exponent \(C\) depending on \(\gamma\)
that
\begin{equation}\label{sum}
                   r\sum_I V_I^{1/2}\ll (n+1)^C r^{1/2}.
\end{equation}
The contribution of a gap \(G\) is at most
\(Cr|G|/(r+\dist(x_I,G))^2\).
Since all \(x_I\) lie outside \(G\), summing
\(r/(r+\dist(x_I,G))\) over the cells costs \(O(n+1)\) by
distance strips of width \(r\) from its two ends.
After taking square roots and summing, generation \(j\le n\)
therefore costs \(O((n+1)\sqrt r\,j^{\gamma/2})\) on the left
of \eqref{sum}. Include the exterior gap separately at the same
cost without the power of \(j\). For \(j>n\), a distance strip
at one point meets \(O(1+r2^j)\) gaps of that generation by
spacing. Summing the kernel bound over strips gives
\(O(2^{-j}j^\gamma)\) at each point. Summing these later levels
before taking the square root proves \eqref{sum}.

Put \(M_r=(\nu_t\times\nu_u)\{(v,w):\|v-w-b\|_\T\le r\}\).
Each cell for \(v\) meets at most a bounded number of possible
translated cells for \(w\), and conversely. Raise the resulting
sum of mass products to \(s\), use subadditivity, and integrate
\(t,u\) separately by \eqref{cell}. Cauchy--Schwarz over the two
lists of cells gives
\[
               \int_{J^2} M_r^s\,dt\,du
               \ll_J r^{2s}\sum_I V_I^{2(1-s)}
               \ll_J (n+1)^C r .
\]
The last step uses \(2(1-s)=1/2\). This estimate already excludes
positive mass on the coincidence line for almost every pair,
including in the purely atomic case. Sum over dyadic scales using
subadditivity once more, with factor \(O_a(r^{-as})\).
The series converges for \(as<1\), uniformly in \(b\).
Taking countably many compact intervals and orders tending up to
\(4/3\) proves the result.
\end{proof}

\section{The reciprocal Mersenne example}

Consider all binary subsums of \(w_i=1/(2^i-1)\) on indices
\(i\ge2\). Their hull has length less than one since
\(w_i\le(4/3)2^{-i}\). At each index \(i\) the gap between
the two children has length
\[
      w_i-\sum_{j>i}w_j
       =\sum_{k\ge2}2^{-ki}\left(1-\frac1{2^k-1}\right)
       \sim \tfrac23\,4^{-i}.
\]
The intervals after index \(i\) have total length
\(2^{i-1}\sum_{j>i}w_j\to1/2\). Thus this is the \(\gamma=0\)
case of \eqref{lengths}, and at a typical point of almost every
measure the mass at depth \(n\) is \(n^{-2+o(1)}\).
For every \(t>0\), the proof of Theorem~\ref{all} also gives
\(\sup_x\nu_t(B_n(x))\ll_t 1/n\), by moving the center of a
nonempty ball into \(K\) and doubling its radius. These estimates
concern the conditional measures. They impose no restriction on
the rationality of an individual subsum.

\section{Verification}
Run \texttt{python3 checks/check.py} from the project directory
or the extracted archive. The checks cover finite gap identities,
run probabilities and overlap counts, and the transform
normalization. The local laws and transition are proved analytically. The checker also tests the free blocks in Section~\ref{exceptional},
the two-scale comparison on finite gap sets and the exponents
in Section~\ref{sharpenergy}.
A separate AI reviewer checked the mathematics and exposition
of the seven- and nine-page drafts of 2 January 2027 and examined
the revised atom construction and sharp energy theorem for
every distinct pair in the twelve-page draft. The same reviewer
proposed the compact atom construction and the initial
almost-everywhere energy result. The opening example and
elementary comparison for two draws were added afterwards.
No formal verification has been performed.

\end{document}